\documentclass[11pt,a4paper]{article}
\usepackage[margin=1.15in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{question}[theorem]{Question}
\theoremstyle{definition}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\R}{\mathbb{R}}

\newcommand{\dd}{\mathrm{d}}
\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\inter}{\operatorname{int}}
\newcommand{\past}{\operatorname{past}}
\hypersetup{pdfauthor={Sai Vemprala},pdftitle={Least-action orders disprove a conjecture of Bollobas and Brightwell}}
\title{Least-action orders disprove a conjecture\\ of Bollob\'as and Brightwell}
\author{Sai Vemprala}
\date{January 2027}
\begin{document}
\maketitle

\begin{abstract}
The chain constant of a box-space can exceed $e$, and it can be as close to $4$ as one likes. A box-space is a partially
ordered probability space in which all intervals are copies of each other up to scale; the cube and the causal diamonds of
Minkowski space are examples. Bollob\'as and Brightwell introduced these spaces in 1991. They attached to each one a
constant $c$ that governs the probability that $s$ random points form a chain, proved $1\le c\le4$, and conjectured
$c\le e$. We disprove this with an order on $\R^4$ that fits in one line. A point records the time, position and velocity
of a particle and a budget; one point precedes another if the particle can get from the first state to the second with
$\frac12\int\ddot x^2$ less than the increase of the budget. All intervals of this order are similar, and $s$ random points
of an interval form a chain in a given order with probability exactly $2\cdot120^s/((3s+2)!\,(2s)!)$. Hence
$c=e(10/9)^{1/5}=2.776\ldots>e$. With the $k$-th derivative in place of the second, $k=1$ gives three-dimensional Minkowski
space, every $k\ge2$ is a counterexample, and $c\to4$ as $k\to\infty$, so the bound $4$ is sharp. The same orders disprove
a conjecture of the author, that a self-similar order whose events are points must come from a homogeneous convex cone. AI
systems found, wrote and refereed the proofs; no human expert has read them.
\end{abstract}

\section{The result}

Take the causal diamond between two events of Minkowski space and scatter points in it at random. Every smaller diamond
inside it is a copy of the whole. Bollob\'as and Brightwell \cite{BB} made this property into a definition. In a partially
ordered measure space $(X,\le,\mu)$ the interval between $x<y$ is $\langle x,y\rangle=\{z:x\le z\le y\}$. A
\emph{box-space} is such a space with $\mu(X)=1$, a least element $0$ and a greatest element $1$, in which any two intervals
of positive measure are isomorphic by an order-isomorphism that multiplies the measure by a constant. Every box-space has a
dimension $d\in[1,\infty]$: the supremum of $\min_i\mu\langle x_i,x_{i+1}\rangle$ over chains
$0=x_0<x_1<\dots<x_n=1$ is $n^{-d}$, for every $n$ \cite[Theorem~1]{BB}. If $d<\infty$, let $G_s$ be the
probability that $s$ independent random points satisfy $x_1\le x_2\le\dots\le x_s$. Then the limit
\[
 c_X=\lim_{s\to\infty}s\,G_s^{1/(ds)}
\]
exists and $1\le c_X\le4$ \cite[Theorem~7]{BB}. This is the \emph{chain constant}. For the cube $[0,1]^d$ it is $e$, for every $d$.
Bollob\'as and Brightwell conjectured that the bound $4$ can be improved \cite[p.~68]{BB}, and then \cite[p.~69]{BB}:
\begin{quote}
\textbf{Conjecture.} The chain constant of every finite-dimensional box-space $X$ is at most $e$.
\end{quote}
Their evidence was that no known space does better than the cube; ``however, it seems likely to be true.''

\medskip
\noindent\textbf{The orders.} Fix an integer $k\ge1$. A point of $\R^{k+2}$ is a triple $p=(t,\xi,a)$: a time $t\in\R$, a state
$\xi=(y_0,\dots,y_{k-1})\in\R^k$, thought of as the values of a function $x$ and its first $k-1$ derivatives, and a budget
$a\in\R$. For $t_p<t_q$ let $A(p,q)$ be the minimum of
\[
 \tfrac12\int_{t_p}^{t_q}x^{(k)}(s)^2\,\dd s
\]
over all $x$ with $k$-th derivative in $L^2$ whose state is $\xi_p$ at time $t_p$ and $\xi_q$ at time $t_q$. Put
\begin{equation}\label{eq:order}
 p<q\quad\Longleftrightarrow\quad t_p<t_q\ \text{ and }\ a_q-a_p>A(p,q).
\end{equation}
Following one path after another shows $A(p,r)\le A(p,q)+A(q,r)$, so this is a strict partial order. For $k=1$ we have
$A(p,q)=(x_q-x_p)^2/(2(t_q-t_p))$, and \eqref{eq:order} says $2\,\Delta t\,\Delta a>(\Delta x)^2$ with $\Delta t>0$: this is the chronological order of
three-dimensional Minkowski space in light-cone coordinates. For $k=2$, with position $x$ and velocity $v$,
\begin{equation}\label{eq:A2}
 A(p,q)=\frac{(\Delta v)^2}{2T}+\frac{6}{T^3}\Bigl(\Delta x-\frac T2(v_p+v_q)\Bigr)^2,\qquad T=t_q-t_p .
\end{equation}
Let $o$ be the origin and $\mathbf e=(1,0,1)$, and let $X_k$ be the interval $\{o,\mathbf e\}\cup\{z:o<z<\mathbf e\}$ with Lebesgue measure divided by
its total mass. Put
\[
 \alpha=1+\tfrac{k^2}2,\qquad\beta=1+\tfrac k2,\qquad d=\alpha+\beta=2+\tfrac{k(k+1)}2 .
\]

\begin{theorem}\label{thm:main}
$X_k$ is a box-space of dimension $d$. For every $s\ge1$,
\begin{equation}\label{eq:Gs}
 G_s=\frac{\Gamma(\alpha)}{\Gamma(\alpha(s+1))\,\Gamma(\beta s+1)}\left(\frac{\Gamma(2\alpha)\Gamma(\beta+1)}{\Gamma(\alpha)}\right)^{s},
 \qquad
 c_{X_k}=e\left(\frac{\Gamma(2\alpha)\Gamma(\beta+1)}{\Gamma(\alpha)\,\alpha^{\alpha}\beta^{\beta}}\right)^{1/d}.
\end{equation}
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.4em]
\item For $k=2$ the dimension is $5$, $G_s=2\cdot120^s/\bigl((3s+2)!\,(2s)!\bigr)$ and $c_{X_2}=e\,(10/9)^{1/5}=2.7761\ldots>e$.
\item $c_{X_k}>e$ for every $k\ge2$.
\item $c_{X_k}\to4$ as $k\to\infty$.
\end{enumerate}
So both conjectures are false, and $4$ is the best constant in Theorem~7 of \cite{BB}.
\end{theorem}

The same holds for longest chains. Let $H_{X,n}$ be the length of a longest chain among the points of a Poisson process of
mean $n$ in $X$. Then $n^{-1/d}H_{X,n}\to m_X$ in probability, where
\begin{equation}\label{eq:BB12}
 \frac{c_X\,d}{e\,\Gamma(d+1)^{1/d}\,\Gamma(1+1/d)}\le m_X\le c_X
\end{equation}
\cite[Theorem~12]{BB}. By Stirling's formula the ratio of the two bounds tends to $1$ as $d\to\infty$. We insert the values
of $c_{X_k}$.

\begin{corollary}\label{cor:longest}
$m_{X_k}\to4$ as $k\to\infty$, and $m_{X_5}\ge2.90>e$.
\end{corollary}

\begin{center}
\small\setlength{\tabcolsep}{4.5pt}
\begin{tabular}{r|rrrrrrrr}
$k$ & 1 & 2 & 3 & 4 & 5 & 10 & 100 & 1000\\ \hline
$k+2$ & 3 & 4 & 5 & 6 & 7 & 12 & 102 & 1002\\
$d$ & 3 & 5 & 8 & 12 & 17 & 57 & 5052 & 500502\\
$c_{X_k}$ & 2.6136 & 2.7761 & 2.9597 & 3.1115 & 3.2304 & 3.5479 & 3.9463 & 3.9944\\
$m_{X_k}\ge$ & 1.7776 & 2.1348 & 2.4570 & 2.7102 & 2.9041 & 3.4028 & 3.9427 & 3.9944
\end{tabular}
\end{center}
\noindent Values are truncated. The value for $k=1$ is the one found in \cite[Corollary~9]{BB} for the three-dimensional cone space.

\section{All intervals are similar}

Write $S=\{u:o<u\}$ and, for $p<q$,
\[
 T(p,q)=t_q-t_p,\qquad J(p,q)=a_q-a_p-A(p,q)>0 .
\]

\begin{lemma}\label{lem:min}
For $T=t_q-t_p>0$ the minimum $A(p,q)$ is attained by exactly one $x$, and $x^{(k)}$ is then a polynomial of degree less than $k$.
Moreover $A(p,q)=\frac12w^{\mathsf T}W_T^{-1}w$, where $w=\xi_q-F_T\xi_p$, $F_T$ is the linear map that carries a state along a motion with
$x^{(k)}=0$ for the time $T$, and $W_T$ is a positive definite matrix with $\det W_T=T^{k^2}\det W_1$.
\end{lemma}
\begin{proof}
Let $g(r)\in\R^k$ have the entries $g_j(r)=r^{k-1-j}/(k-1-j)!$, $0\le j<k$. By Taylor's formula the end condition for $u=x^{(k)}$ is
$\int_0^Tg(T-s)u(t_p+s)\,\dd s=w$. The $g_j$ are linearly independent, so $W_T=\int_0^Tg(r)g(r)^{\mathsf T}\dd r$ is positive definite. By
orthogonal projection in $L^2[0,T]$ the least $\frac12\int u^2$ is $\frac12w^{\mathsf T}W_T^{-1}w$, attained only by
$u(t_p+s)=g(T-s)^{\mathsf T}W_T^{-1}w$. The entry $(i,j)$ of $W_T$ is $T^{2k-1-i-j}$ times a constant, so
$W_T=D\,W_1D$ with $D=\operatorname{diag}(T^{k-j-1/2})_{0\le j<k}$, and $\det D^2=T^{k^2}$.
\end{proof}

So $A$ is continuous on $\{t_p<t_q\}$, the relation \eqref{eq:order} is open, and $o<\mathbf e$ because $A(o,\mathbf e)=0$. Intervals are bounded: if $p<z<q$,
then $t_z$ and $a_z$ lie between those of $p$ and $q$, and the path through $z$ has $\int(x^{(k)})^2\le2(a_q-a_p)$, which bounds $\xi_z$.

\begin{lemma}\label{lem:sym}
The following bijections of $\R^{k+2}$ preserve $<$ in both directions, multiply Lebesgue measure by a constant, and multiply
$T(p,q)$ and $J(p,q)$ by constants.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.4em]
\item \emph{Translations:} $L_g(t,\xi,a)=(t_g+t,\ \xi+F_t\xi_g,\ a_g+a)$. They form a group, which makes $\R^{k+2}$ a group with unit $o$ and
product $gp=L_g(p)$. All constants are $1$.
\item \emph{Scalings,} for $l,m>0$: $D_{l,m}(t,\xi,a)=(lt,\,(ml^{k-j}y_j)_j,\,lm^2a)$. The constants are $l^{2+k(k+1)/2}m^{k+2}$ for the measure, $l$
for $T$ and $lm^2$ for $J$.
\item \emph{Controls,} for a polynomial $\omega$ of degree less than $k$: let $\eta$ be the polynomial with $\eta^{(k)}=\omega$ and zero state at
time $0$, and
\[
 \Phi_\omega(t,\xi,a)=\Bigl(t,\ \xi+(\eta^{(j)}(t))_j,\ a+\sum_{j=0}^{k-1}(-1)^j\omega^{(j)}(t)\,y_{k-1-j}+\tfrac12\int_0^t\omega^2\Bigr).
\]
All constants are $1$, and $\Phi_\omega(o)=o$.
\end{enumerate}
\end{lemma}
\begin{proof}
Each map comes from an operation on functions: $x\mapsto x$ plus a motion with vanishing $k$-th derivative, together with a shift of
time; $x(s)\mapsto ml^kx(s/l)$; and $x\mapsto x+\eta$. Each of these is a bijection between the functions joining two states and the functions joining
the two image states. In (a) the integral in $A$ does not change; the group property holds because $F_{t+t'}=F_tF_{t'}$. In (b) the
integral is multiplied by $lm^2$. In (c) it increases by $\int\omega x^{(k)}+\frac12\int\omega^2$. Since $\omega^{(k)}=0$,
\[
 \frac{\dd}{\dd s}\sum_{j=0}^{k-1}(-1)^j\omega^{(j)}x^{(k-1-j)}=\omega\,x^{(k)},
\]
the sum being telescopic. So the increase is the difference, between the two ends, of the function of $(t,\xi)$ that $\Phi_\omega$ adds to
$a$, and $J$ is unchanged. In (a) and (c) the map $\xi\mapsto\xi+\dots$ is a shift for fixed $t$, and $a$ is shifted by a function of $(t,\xi)$; so the
Jacobian determinant is $1$. In (b) it is $l\cdot lm^2\cdot\prod_{j<k}ml^{k-j}$. The inverses have the same form.
\end{proof}

\begin{proposition}\label{prop:similar}
For every pair $p<q$ there is a composition of the maps of Lemma~\ref{lem:sym} that takes $(o,\mathbf e)$ to $(p,q)$. Consequently the
Lebesgue measure of $\{z:p<z<q\}$ is
\begin{equation}\label{eq:V}
 V(p,q)=\kappa\,T(p,q)^{\alpha}J(p,q)^{\beta},\qquad\kappa=V(o,\mathbf e)\in(0,\infty).
\end{equation}
\end{proposition}
\begin{proof}
By a translation we may take $p=o$; put $T=t_q$, $J=J(o,q)$. Choose $l=T$ and $lm^2=J$; then $D_{l,m}\mathbf e=(T,0,J)$. Let $\omega$ be the control $x^{(k)}$ of the minimiser from
$o$ to $q$, a polynomial of degree less than $k$ by Lemma~\ref{lem:min}. Then $\Phi_\omega(T,0,J)$ has time $T$, state $\xi_q$ and budget $J+\frac12\int_0^T\omega^2=J+A(o,q)=a_q$,
so it is $q$. The constant for the measure is $l^{2+k(k+1)/2}m^{k+2}=T^{2+k(k+1)/2-\beta}J^{\beta}=T^{\alpha}J^{\beta}$, as $2\beta=k+2$ and $\alpha+\beta=2+k(k+1)/2$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}, first statement]
By Proposition~\ref{prop:similar} all intervals of $X_k$ are isomorphic up to a constant factor of the measure; adding the two end points to an open
interval changes nothing, since points have measure $0$. So $X_k$ is a box-space. Let $o=x_0<\dots<x_n=\mathbf e$, $T_i=T(x_i,x_{i+1})$, $J_i=J(x_i,x_{i+1})$. Then
$\sum T_i=1$ and $\sum J_i=1-\sum A(x_i,x_{i+1})\le1$. By the inequality of the arithmetic and geometric means
\[
 \min_iT_i^{\alpha}J_i^{\beta}\le\Bigl(\prod_iT_i\Bigr)^{\alpha/n}\Bigl(\prod_iJ_i\Bigr)^{\beta/n}\le n^{-(\alpha+\beta)},
\]
with equality for $x_i=(i/n,0,i/n)$. By \eqref{eq:V}, after division by $\kappa$, the dimension is $\alpha+\beta=d$.
\end{proof}

\section{The chain constant}

Put $\rho(u)=T(o,u)^{\alpha}J(o,u)^{\beta}$ for $u\in S$, and $\chi(t,\xi,a)=e^{-t-a}$. By Lemma~\ref{lem:sym}(a), $\chi(gp)=\chi(g)\chi(p)$, and Lebesgue measure is
invariant under left translations.

\begin{lemma}\label{lem:H}
For real $q>-1/\beta$, with a constant $C_k>0$,
\[
 I(q):=\int_S\rho(u)^q\chi(u)\,\dd u=C_k\,\Gamma(\alpha(q+1))\,\Gamma(\beta q+1).
\]
\end{lemma}
\begin{proof}
Let $u=(t,\xi,J+A(o,(t,\xi,\cdot)))$. By Lemma~\ref{lem:min} the integral of $e^{-A}$ over $\xi\in\R^k$ is $(2\pi)^{k/2}(\det W_t)^{1/2}=C_kt^{k^2/2}$. Hence
$I(q)=C_k\int_0^\infty t^{\alpha q+k^2/2}e^{-t}\,\dd t\int_0^\infty J^{\beta q}e^{-J}\,\dd J$, and $k^2/2+1=\alpha$.
\end{proof}

\begin{lemma}\label{lem:conv}
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.4em]
\item For $s\ge0$ and $u\in S$ the measure of $\{(x_1,\dots,x_s):o<x_1<\dots<x_s<u\}$ is $\dfrac{I(0)^{s+1}}{I(s)}\,\rho(u)^s$. In particular $\kappa=I(0)^2/I(1)$.
\item For $r\ge0$ and $u\in S$, $\displaystyle\int_{o<z<u}V(o,z)^rV(z,u)^r\,\dd z=\kappa^{2r}\frac{I(r)^2}{I(2r+1)}\,\rho(u)^{2r+1}$.
\end{enumerate}
\end{lemma}
\begin{proof}
Let $f$ be a composition as in Proposition~\ref{prop:similar} that takes $(o,\mathbf e)$ to $(o,u)$. It multiplies the measure by $\rho(u)$, since $\rho(\mathbf e)=1$, and it multiplies
$V(o,z)$ and $V(z,\mathbf e)$ by $\rho(u)$ as well. So the left side of (a) is $c\,\rho(u)^s$ and the left side of (b) is $c'\rho(u)^{2r+1}$, with constants $c,c'$ that do not depend on $u$. To find $c$, multiply by $\chi(u)$ and integrate over $S$. Substitute
$u_1=x_1$, $u_{i+1}=x_i^{-1}x_{i+1}$, $u_{s+1}=x_s^{-1}u$; by invariance the new variables range independently over $S$, and
$\chi(u)=\prod\chi(u_i)$. This gives $c\,I(s)=I(0)^{s+1}$. In the same way $c'I(2r+1)=\kappa^{2r}I(r)^2$. For $s=1$ the left side of (a) is $V(o,u)=\kappa\,\rho(u)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}, remaining statements]
Lemma~\ref{lem:conv}(a) with $u=\mathbf e$ gives
\[
 G_s=\kappa^{-s}\frac{I(0)^{s+1}}{I(s)}=\frac{I(0)}{I(s)}\Bigl(\frac{I(1)}{I(0)}\Bigr)^s ,
\]
and Lemma~\ref{lem:H} turns this into \eqref{eq:Gs}. By Stirling's formula
$\log\bigl(\Gamma(\alpha(s+1))\Gamma(\beta s+1)\bigr)=ds\log s-ds+s\log(\alpha^\alpha\beta^\beta)+O(\log s)$, which gives the formula for $c_{X_k}$.

(i) For $k=2$ we have $\alpha=3$, $\beta=2$, $\Gamma(6)\Gamma(3)/\Gamma(3)=120$ and $\alpha^\alpha\beta^\beta=108$.

(ii) Let $Q=\Gamma(2\alpha)\Gamma(\beta+1)/(\Gamma(\alpha)\alpha^\alpha\beta^\beta)$; we need $Q>1$. For $k=2$, $Q=10/9$. Let $k\ge3$. By the duplication formula
$\Gamma(2\alpha)/\Gamma(\alpha)=2^{2\alpha-1}\Gamma(\alpha+\frac12)/\sqrt\pi$. Log-convexity of $\Gamma$ gives $\Gamma(\alpha+1)^2\le\Gamma(\alpha+\frac12)\Gamma(\alpha+\frac32)=(\alpha+\frac12)\Gamma(\alpha+\frac12)^2$.
With $\Gamma(x+1)\ge\sqrt{2\pi x}\,(x/e)^x$ this yields
\[
 \Gamma(\alpha+\tfrac12)\ge\sqrt{2\pi}\,(\alpha/e)^\alpha\Bigl(1+\frac1{2\alpha}\Bigr)^{-1/2}\ge\sqrt{2\pi}\,(\alpha/e)^\alpha e^{-1/(4\alpha)},
\]
and therefore
\[
 \log Q\ \ge\ \alpha(\log4-1)-\beta+\tfrac12\log(\pi\beta)-\frac1{4\alpha}.
\]
For $k=3$, where $\alpha=\frac{11}2$ and $\beta=\frac52$, the right side is greater than $0.6$. Its derivative in $k$ is at least $k(\log4-1)-\frac12>0$ for $k\ge3$. So $Q>1$.

(iii) With $B=k^2/2$, Stirling's formula gives $\log\bigl(\Gamma(2\alpha)/\Gamma(\alpha)\bigr)-\alpha\log\alpha=B(\log4-1)+O(\log B)$ and
$\log\Gamma(\beta+1)-\beta\log\beta=O(k)$, while $d=B+O(k)$. So $Q^{1/d}\to4/e$.
\end{proof}

\section{These orders do not come from cones}\label{sec:cones}

Let $K\subset\R^n$ be a closed convex cone with interior points that contains no line, and suppose that its linear automorphisms act transitively on
$\inter K$. With $x<y$ for $y-x\in\inter K$, all intervals are similar; this is the order of a \emph{homogeneous cone}. The cube and the
causal diamonds are of this kind. In \cite[Conjecture~6.1]{P} the author conjectured the following. Let $(X,<,\mu)$ be an ordered probability space in which two random points form an interval of positive measure with positive probability, and two
random points of such an interval are comparable with positive probability. If almost every interval of positive measure gives the same law for the order of $n$ random points, for every $n$, and if the events of $X$ are points, then this law is that of a homogeneous cone. ``Events are
points'' is the axiom that, of two incomparable random points, almost surely each has in its past a set of positive measure that is not in the past of the other, and likewise for futures. Without it the minimal spaces
of \cite{BB} are counterexamples: there the pasts of two incomparable points are nested.

\begin{theorem}\label{thm:cone}
The events of $X_k$ are points, for every $k\ge1$. For $k\ge2$ the law of the order of $n$ random points of $X_k$, $n\ge1$, is not the law of any homogeneous cone. So the
conjecture of \cite{P} is false.
\end{theorem}
\begin{proof}
By Theorem~\ref{thm:main} and \cite[Lemma~2.4]{P}, $X_k$ is self-similar in the sense of \cite{P}; its order is measurable because \eqref{eq:order} is open.

\emph{Events are points.} In the integral form of the axiom \cite[Lemma~3.6]{P} we have to show that the set of incomparable pairs $(p,q)$ for which $\past(p)\setminus\past(q)$ has measure $0$ is a null
set, and the same for futures. Let $(p,q)$ be such a pair. The points $p_\varepsilon=(t_p-\varepsilon,F_{-\varepsilon}\xi_p,a_p-\varepsilon)$ satisfy $A(p_\varepsilon,p)=0$, so $p_\varepsilon<p$, and $p_\varepsilon\to p$; also $o<p_\varepsilon$ for small $\varepsilon$, since the relation is open. Each of them with small $\varepsilon$ has a neighbourhood
in $\past(p)$, and this neighbourhood meets $\past(q)$. So $p$ lies in the closure of $\past(q)$ but not in $\past(q)$, hence in $\{t=t_q\}\cup\{a=a_q-A(\cdot,q)\}$, which has measure $0$
for each $q$. The map $(t,(y_j),a)\mapsto(-t,((-1)^jy_j),-a)$ reverses the order and preserves Lebesgue measure; followed by the translation $L_{\mathbf e}$ it exchanges $o$ and $\mathbf e$ and maps $X_k$ onto itself. This gives the statement for futures.

\emph{The law.} For $r\ge1$ let $P_r$ be the probability that, of $2r+1$ random points, the points $2,\dots,r+1$ lie below point $1$ and the points $r+2,\dots,2r+1$ above it. It is determined by the law of the order of $2r+1$
points. Given point $1$ at $z$, the other points are independent, so by Lemma~\ref{lem:conv}(b)
\[
 P_r=\frac1\kappa\int_{o<z<\mathbf e}\Bigl(\frac{V(o,z)}\kappa\Bigr)^r\Bigl(\frac{V(z,\mathbf e)}\kappa\Bigr)^r\dd z=\frac{I(r)^2}{\kappa\,I(2r+1)}=C\,\frac{\Gamma(\alpha(r+1))^2\,\Gamma(\beta r+1)^2}{\Gamma(2\alpha(r+1))\,\Gamma(2\beta r+\beta+1)} ,
\]
and Stirling's formula gives $P_r\sim C'\,4^{-dr}r^{-\beta}$.

Now let $K\subset\R^n$ be a homogeneous cone, $V(y)$ the volume of $\inter K\cap(y-\inter K)$, and $\varphi(y)=\int_{K^*}e^{-\langle y,\eta\rangle}\dd\eta$. For $g\in\Aut(K)$ we have $V(gy)=|\det g|V(y)$ and $\varphi(gy)=|\det g|^{-1}\varphi(y)$, so
$V=\mathrm{const}/\varphi$ on $\inter K$. The Hessian of $\log\varphi$ at $y$ is the covariance matrix of a probability measure with a density, so it is positive definite. Fix $\mathbf e\in\inter K$. The function $F(z)=\log V(z)+\log V(\mathbf e-z)$ is therefore
strictly concave on the interval between $0$ and $\mathbf e$, with negative definite Hessian, and symmetric about $\mathbf e/2$, which is its only maximum. There $V(\mathbf e/2)^2/V(\mathbf e)^2=4^{-n}$. Since $V(z)V(\mathbf e-z)$ extends continuously by $0$ to the boundary of the interval, Laplace's method applies to
\[
 P_r=\frac1{V(\mathbf e)}\int\Bigl(\frac{V(z)V(\mathbf e-z)}{V(\mathbf e)^2}\Bigr)^r\dd z\ \sim\ C''\,4^{-nr}r^{-n/2}.
\]
If the two laws agree, then $n=d$ from the exponential rate and $n/2=\beta=(k+2)/2$ from the power of $r$. So $d=k+2$, that is, $k(k+1)/2=k$, and $k=1$.
\end{proof}

In words: the volume of intervals of $X_k$ scales as in dimension $d=2+k(k+1)/2$, but $X_k$ is a region of $\R^{k+2}$. In a cone the two
numbers agree. The law of the random order sees both of them: the first is the exponential rate, the second the power.

\begin{remark}\label{rem:known}
No theorem of \cite{P} is contradicted. But statement (D) of \cite[Section~6.1]{P}, which was given there without proof, is false. For $k\ge2$ the group of Lemma~\ref{lem:sym}(a) is non-abelian, it is a Carnot group with the dilations
$D_{l,1}$, and $S$ is an open semigroup invariant under them whose intervals are bounded and all have one law. The theorem there on continuous fields of cones does not apply: up to its two end points $X_k$ is an open set with Lebesgue measure and an order given by a rational function, but the directions of motion at a point are those with $\dd y_j=y_{j+1}\dd t$ for $j<k-1$ and
$(\dd y_{k-1})^2\le2\,\dd t\,\dd a$. They fill a cone of dimension $3$, which has no interior in $\R^{k+2}$ for $k\ge2$. In \cite{F} the conclusion of the conjecture is proved under one more hypothesis, that no direction is preferred. For $k\ge2$ the spaces $X_k$ do not satisfy it: otherwise \cite[Theorem~1.1]{F} would make their law that of a Lorentz cone, against Theorem~\ref{thm:cone}. So this
hypothesis cannot be omitted there.
\end{remark}

\begin{question}
Let $X$ be a finite-dimensional box-space, realised on an open subset of $\R^n$ with Lebesgue measure and an open order, whose events are points. Is its dimension in the sense of \cite{BB} at least $n$, and if it equals $n$, is $X$ isomorphic to an interval of a homogeneous cone?
\end{question}

\section{Notes}

\paragraph{Relation to earlier work.} Box-spaces, the dimension, the chain constant, the bounds \eqref{eq:BB12} and the conjecture are from \cite{BB}. That certain spacetimes encode least action is an idea that goes back to
Eisenhart's lift of classical mechanics; Minguzzi \cite{Minguzzi} gives a causal version, of which the case $k=1$ is the simplest instance. The function \eqref{eq:A2} is the exponent of the transition density that Kolmogorov found in 1934 for a particle whose velocity
is a Brownian motion \cite{Kolmogorov}. Kaneko \cite{Kaneko} and Vignali \cite{Vignali} study the box property for cones. On 3 January 2027 we searched Hexagon, GitHub, Zenodo and the web for an earlier disproof of the conjecture of \cite{BB} and for these orders, and found neither. Some of the searches on Zenodo were refused by the server.

\paragraph{How this was done, and what has been checked.} The orders $X_k$ were found by an AI system (Claude) that had been asked to prove the conjecture of \cite{P} in a special case. A second instance, given only the definitions and the example, re-derived Theorem~\ref{thm:cone} and the similarity of the intervals and found no error.
The application to the conjecture of \cite{BB} was found while comparing with that paper; a third instance, given \cite{BB} and the proof, confirmed it, also by computing $c_{X_2}$ in a second way, through Theorem~8 of \cite{BB}, and by sampling: for $k=2$ it estimated $G_2=0.02954\pm0.00025$ against the exact value $5/168=0.02976\ldots$, without using the maps of Lemma~\ref{lem:sym}. The present text was written afterwards, also by an AI system. A fourth instance then refereed the whole paper, re-deriving every proof for all $k$; it found no false step, and its corrections to the text, one digit in the table among them, have been made.
No human expert has read the proofs, and they have not been checked in Lean. A short program in the ancillary files tests the identities of Lemma~\ref{lem:sym} and Proposition~\ref{prop:similar} in exact arithmetic for $k\le4$, samples the order for $k=2$, and evaluates the formulas.

\end{document}